\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Equality intervals for greedy sequences avoiding consecutive sums},
  pdfauthor={Krish Sardesai},
  pdfsubject={Investigation initiated and results verified by Krish Sardesai. Proofs and manuscript developed with OpenAI Codex.}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.3ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother
\newcommand{\toprule}{\hline\noalign{\vskip 3pt}}
\newcommand{\midrule}{\noalign{\vskip 2pt}\hline\noalign{\vskip 2pt}}
\newcommand{\bottomrule}{\noalign{\vskip 2pt}\hline}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\newcommand{\oeis}[1]{\href{https://oeis.org/#1}{\textup{#1}}}
\begin{document}
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
{\LARGE Equality intervals for greedy sequences\\[2pt]avoiding consecutive sums\par}
\vspace{.7em}
{\large Krish Sardesai\par}
\vspace{.24em}
{\small Investigation and verification of results \quad $\cdot$ \quad 15 December 2026\par}
\end{center}
\noindent\textbf{Abstract.}\enspace Scan the positive integers in order, omitting each sum of $m$ consecutive
retained terms. Write $b_n$ for the sum beginning at the $n$th retained
term. For every $m\ge3$ the paper proves Thanh's conjecture on the maximal
intervals where $b_n=(m+1)n$. For each integer $1\le s<\binom m2$,
the indices with $b_n-(m+1)n<s$ form runs of lengths
$sm,sm^3,sm^5,\ldots$, separated by gaps that also grow by a factor
of $m^2$. A single comparison at a smaller index determines $m$
consecutive threshold tests. The same method gives all runs of length at
least $m$ attaining the upper bound for the retained terms. The main
results are formalized in Lean~4.

\medskip
\noindent\begin{minipage}{\linewidth}\small
\hrule height .35pt\vspace{5pt}
\textbf{Contributions and use of AI.}
Krish Sardesai initiated the investigation, requested numerical checks and
formal verification, verified the results, and communicated them to
Ho\`ang Xu\^an Thanh. OpenAI Codex selected the problem, developed the
proofs, wrote the programs and Lean formalization, and drafted the manuscript.
This preprint has not undergone external peer review.
\par\vspace{5pt}\hrule height .35pt
\end{minipage}
\section{The interval problem}

Fix an integer $m\ge3$. Starting with the empty list, examine the positive
integers in increasing order. Append an integer unless it is the sum of
$m$ consecutive entries already on the list. Every finite list excludes
only finitely many candidates, so this rule defines an infinite sequence
$a_1<a_2<\cdots$. A sum involving a newly appended term exceeds that
term. Thus appending it cannot create a forbidden representation of any
earlier entry.

Put
\[
 b_n=\sum_{\ell=0}^{m-1}a_{n+\ell}, \qquad
 T=\binom m2,\qquad c_n=b_n-(m+1)n.
\]
For example, when $m=4$ the two sequences begin
\[
\begin{aligned}
 (a_n)&=(1,2,3,4,5,6,7,8,9,11,12,13,15,16,17,19,\ldots),\\
 (b_n)&=(10,14,18,22,26,30,35,40,45,51,\ldots).
\end{aligned}
\]
The first four equalities $b_n=5n$ occur at $n=6,7,8,9$. The next
one occurs at $n=90$ and begins a run of $64$ equalities.

Ho\`ang Xu\^an Thanh proved $0\le c_n<T$ and related the two extreme values of $c_n$
at different scales \cite[Theorem~2.14 and Lemma~2.17]{book}. He
conjectured the following exact description of the zero set
\cite[Conjecture~4.9]{partii}, \cite[Conjecture~2.18]{book}. All
intervals in this paper include both endpoints.

\begin{theorem}[Thanh's conjecture]\label{thm:thanh}
Let $D=T+m-1$. The maximal intervals on which $b_n=(m+1)n$ are
$[L_j,R_j]$, $j=0,1,\ldots$, where
\[
\begin{aligned}
 L_0&=T, & L_{j+1}&=m^2 L_j-T,\\
 R_0&=D, & R_{j+1}&=m^2 R_j+D.
\end{aligned}
\]
The interval $[L_j,R_j]$ contains $m^{2j+1}$ integers.
\end{theorem}

The same argument determines the positions of every value of $c_n$.
For $1\le s<T$ define a binary word $W_s$ whose $n$th digit is $1$
if $c_n<s$ and $0$ otherwise. In a word, $x^d$ denotes $d$ copies
of the digit $x$.

\newpage
\begin{theorem}[All thresholds]\label{thm:words}
For every $n\ge1$ we have $0\le c_n<T$. For integers $s,t>0$ with
$s+t=T$,
\begin{equation}\label{eq:word}
 W_s=0^t\,1^{sm}\,0^{tm^2}\,1^{sm^3}\,0^{tm^4}\,1^{sm^5}\cdots .
\end{equation}
Pair $j\ge0$ consists of $t m^{2j}$ zeros followed by $s m^{2j+1}$ ones.
\end{theorem}

In particular, $c_n$ is the number of words $W_s$ with a zero in
position $n$. When $m=4$, the first pairs of runs in $W_1$, $W_3$ and
$W_5$ are $0^5 1^4$, $0^3 1^{12}$ and $0^1 1^{20}$, respectively.
Each subsequent pair multiplies both lengths by $16$.

The sequences $(a_n)$ for $m=3,4$ are \oeis{A394576} and
\oeis{A394676}, respectively \cite{oeis}. Kimberling and Moses
\cite[p.~3]{km} proposed the three-term complementary equation with
the two sequences interchanged. The case $m=3$ also appears in
Project Euler problem~1017 \cite{euler}. A solution by first
differences gives a block description in this case
\cite[Sections~5--6]{solve}.

\section{A comparison at one index}

Each $b_i$ exceeds its last summand, so it is omitted when the scan
reaches it. Conversely, every omitted integer is a $b_i$ by definition.
Since $b_{i+1}-b_i=a_{i+m}-a_i\ge m$, the $b_i$ list the omitted
integers in increasing order. Put
\[
 h_i=b_i-i=mi+c_i,\qquad \eta(u)=a_u-u.
\]
Exactly $i-1$ omissions precede $b_i$, so $h_i$ counts retained terms
strictly below $b_i$. In particular $b_i<a_u$ if and only if $h_i<u$.
Counting the omissions before $a_u$ now gives
\[
 \eta(u)=\#\{i\ge1:h_i<u\}, \qquad h_{i+1}-h_i\ge m-1.
\]
The counting identity is the inverse relation of Lambek and Moser
\cite{lm}. Substituting $a_u=u+\eta(u)$ into the definition of $c_n$ gives
\[
 c_n=T-n+\sum_{\ell=0}^{m-1}\eta(n+\ell).
\]

\begin{lemma}\label{lem:compare}
Let $0\le t\le T$ be an integer. If $1\le n\le t$, then
$c_n\ge T-t$. Otherwise write $n=t+m(k-1)+r$, where $k\ge1$ and
$1\le r\le m$. Then
\begin{equation}\label{eq:compare}
 c_n<T-t\quad\Longleftrightarrow\quad c_k\ge t.
\end{equation}
\end{lemma}

\begin{proof}
Since $\eta\ge0$, the sum formula gives $c_n\ge T-n$, proving
the first assertion. For $n>t$, set $q=mk+t=n+m-r$. By the same
formula and the definition of $h_k$, it suffices to show
\[
 \sum_{\ell=0}^{m-1}\eta(n+\ell)<m(k-1)+r
 \quad\Longleftrightarrow\quad h_k\ge q.
\]
The last $r$ positions of the window $[n,n+m-1]$ begin at $q$.

Suppose $h_k\ge q$. For the first $m-r+1$ indices $u$ of the window
we have $u\le q\le h_k$, whence $\eta(u)\le k-1$. For the remaining
$r-1$ indices, $u\le n+m-1\le h_{k+1}$ by the spacing of the $h_i$, whence
$\eta(u)\le k$. The sum is at most $m(k-1)+r-1$.

Suppose instead that $h_k<q$. The last $r$ indices $u$ satisfy
$u\ge q>h_k$, so $\eta(u)\ge k$. If $k>1$, then
\[
 h_{k-1}\le h_k-(m-1)\le q-m=n-r<n.
\]
Consequently $\eta(u)\ge k-1$ throughout the window, a bound that
also holds for $k=1$. The sum is at least $m(k-1)+r$.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:words}]
We first prove both bounds by strong induction on $n$. The first $m$
terms are $1,\ldots,m$, so $c_1=T-1$. For $n>1$, apply
Lemma~\ref{lem:compare} with $t=0$. Since $k=\ceil{n/m}<n$, the
induction hypothesis $c_k\ge0$ gives $c_n<T$. With $t=T$ the lemma
gives $c_n\ge0$ immediately if $n\le T$. Otherwise
$k=\ceil{(n-T)/m}<n$ and $c_k<T$, so \eqref{eq:compare} rules out
$c_n<0$.

Let $\rho_d$ repeat each digit of a word $d$ times, and let a bar exchange
zeros and ones. For $s+t=T$ with $s,t>0$, the first $t$ digits of
$W_s$ vanish. By \eqref{eq:compare}, group $k$ of the remaining digits consists
of $m$ copies of the complement of digit $k$ of $W_t$. Hence
\[
 W_s=0^t \rho_m(\overline{W_t}),\qquad
 W_t=0^s \rho_m(\overline{W_s}).
\]
Substituting the second identity into the first gives
\begin{equation}\label{eq:fixed}
 W_s=0^t\,1^{ms}\,\rho_{m^2}(W_s).
\end{equation}
Iteration determines arbitrarily long prefixes and gives
\eqref{eq:word}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thanh}]
By the bounds just proved, the ones in $W_1$ mark precisely the
zeros of $c_n$. The initial pair $0^{T-1}1^m$ has length $D$.
By \eqref{eq:fixed}, each run $[L_j,R_j]$ of ones gives the next run
\[
 [D+m^2(L_j-1)+1,\ D+m^2R_j].
\]
Since $D+1-m^2=-T$, these are the stated recurrences. Every intervening
zero run is nonempty, and \eqref{eq:word} gives the lengths.
\end{proof}

\section{Long runs at the upper bound}

The other extreme, $c_n=T-1$, controls equality in Thanh's upper
bound for $a_n$ \cite[Corollary~2.15 and Remark~2.16]{book}. For
$m=4$ an earlier Lean proof of the upper bound appears in \cite{xor}.
Define
\[
 U_n=n+\floor{\frac{n-1}{m}},\qquad
 P_j=\bigl(1+m(T-1)\bigr)\frac{m^{2j}-1}{m^2-1}\quad(j\ge0).
\]

\begin{corollary}\label{cor:runs}
We have $a_n\le U_n$ for all $n$. The maximal runs of $a_n=U_n$
of length at least $m$ are exactly
\begin{equation}\label{eq:runs}
 [P_j+1,\ P_j+m^{2j}+m-1]\qquad(j\ge0).
\end{equation}
Their lengths are $m^{2j}+m-1$.
\end{corollary}

\begin{proof}
Since $h_i=mi+c_i\ge mi$, counting $h_i<n$ gives
$\eta(n)\le\floor{(n-1)/m}$. Write $n-1=mq+r$, $0\le r<m$.
Of the $m$ floors in the sum of $U_{n+\ell}$, exactly $r$ equal
$q+1$ and the others equal $q$. Their sum is $n-1$, so
\[
 \sum_{\ell=0}^{m-1}\bigl(U_{n+\ell}-a_{n+\ell}\bigr)=T-1-c_n.
\]
Each summand is nonnegative. Thus a window of $m$ equalities starts
at $n$ precisely when $W_{T-1}$ has a zero there.

By \eqref{eq:word}, the zero run in pair $j$ of $W_{T-1}$ has length
$m^{2j}$. The preceding $j$ pairs occupy
\[
 \sum_{i=0}^{j-1}\bigl(1+m(T-1)\bigr)m^{2i}=P_j
\]
positions. A maximal run of equalities $[u,v]$ of length at least $m$ gives
the maximal run $[u,v-m+1]$ of window starts, and conversely.
Extending the zero runs by $m-1$ positions on the right gives
\eqref{eq:runs}.
\end{proof}

\newpage
For $m=4$, $U_n=\floor{(5n-1)/4}$ and \eqref{eq:runs} becomes
\[
 \left[\frac{7\cdot16^j-2}{5},\ \frac{12\cdot16^j+8}{5}\right].
\]
This proves the length formula in Conjecture~2 of \oeis{A394676}
for all maximal runs of length at least four. Shorter runs occur too.
For instance, $a_{16}=U_{16}=19$ is an isolated equality.
The first five long runs are
\begin{center}\small
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}crrr@{}}
\toprule
$j$ & First index & Last index & Length\\
\midrule
0 & 1 & 4 & 4\\
1 & 22 & 40 & 19\\
2 & 358 & 616 & 259\\
3 & 5\,734 & 9\,832 & 4\,099\\
4 & 91\,750 & 157\,288 & 65\,539\\
\bottomrule
\end{tabular}
\end{center}
For $j=2,3,4$, both endpoints in revision 24 of \oeis{A394676}
are one too large. Thanh's later software \cite{code} already uses
the corrected endpoints. Indeed, the right endpoint in \eqref{eq:runs}
simplifies to $\bigl(m(m+2)m^{2j}+m^2\bigr)/(2(m+1))$, the formula
in that program with its index $k=j+1$.

\section{Formal verification}

The accompanying Lean~4.29.0 development uses only the standard
library. The sequence starts at index $0$ in Lean, so the term at
index $i$ is $a_{i+1}$ here. To avoid subtraction in the natural
numbers, the threshold predicate tests
$b_{i+1}<(m+1)(i+1)+s$ directly.

In the namespace \texttt{Greedy}, \texttt{greedy\_exists\_unique}
establishes existence and uniqueness. For Theorem~\ref{thm:thanh},
\texttt{thanh\_conjecture} identifies the equality set,
\texttt{equality\_runs} proves maximality and \texttt{thanh\_length}
gives the lengths. The bounds and word formula of Theorem~\ref{thm:words} are
\texttt{sum\_bounds} and \texttt{all\_thresholds}. Corollary~\ref{cor:runs}
combines \texttt{term\_bound} and \texttt{long\_runs}.
For $m=4$, \texttt{corrected\_run} proves that equality holds throughout
$[358,616]$ and fails at $357$ and $617$.

\medskip
\noindent\textbf{Source files.} The
\href{https://github.com/ksardesai/greedy-equality-intervals/releases/tag/v1.0}{original release (v1.0, 14 December 2026)}
contains the initial manuscript, Lean source and numerical checks.
This revision identifies the human contributor and preserves the
mathematical results and Lean proof. No claim of priority is made.

\end{document}